\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Variance bounds for rejective sampling and particle resampling},pdfauthor={Eren Ercan}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\newcommand{\E}{\mathbb{E}}

\newcommand{\ind}{\mathbf{1}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}

\definecolor{sea}{HTML}{075E76}
\definecolor{rust}{HTML}{A33D21}
\definecolor{mist}{HTML}{E8F2F3}
\definecolor{ash}{HTML}{46525E}
\tikzset{flow/.style={-{Stealth[length=2mm]},thick,sea},hot/.style={very thick,rust},cool/.style={very thick,sea},
pt/.style={circle,fill=sea,inner sep=2.2pt},markpt/.style={circle,fill=rust,inner sep=2.3pt},
tag/.style={draw=sea,fill=mist,rounded corners=2pt,inner sep=4pt},every node/.style={font=\small}}
\title[Variance bounds for particle resampling]{Variance bounds for rejective sampling and particle resampling}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{1 January 2027, revised 2 January 2027}
\theoremstyle{definition}
\newtheorem*{slateconjecture}{Conjecture}
\newtheorem{slatequestion}{Question}
\begin{document}
\begin{abstract}
Let $V$ sum the minimum individual offspring variances. Before normalization every unbiased fixed-size sampler has worst variance at least $V/4$ on unit-interval tests. A two-sample identity bounds the rejective design by $V/4+1/4$ and gives a two-sided error bound for its variance in every direction. A second rule has logarithmic additive loss and takes linear expected time in the unit-cost sampling model.
\end{abstract}
\maketitle
\vspace{-1.45em}
\tableofcontents
\vspace{-1.65em}
\begin{center}
\small
\renewcommand{\arraystretch}{1.06}
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule
\textbf{Result}&\textbf{Scope}&\textbf{Proof}\\
\midrule
\hyperref[thm:C]{Theorem C} & A pair selection rule within logarithmic additive loss of minimax & \hyperref[pf:C]{p.~\pageref*{pf:C}}\\
\hyperref[thm:D]{Theorem D} & A uniform variance bound for all future test directions & \hyperref[pf:D]{p.~\pageref*{pf:D}}\\
\hyperref[thm:E]{Theorem E} & Uniform additive error in the rejective variance formula & \hyperref[pf:E]{p.~\pageref*{pf:E}}\\
\hyperref[thm:A]{Theorem A} & A finite game on class totals with sharp attainable variance & \hyperref[pf:A]{p.~\pageref*{pf:A}}\\
\hyperref[thm:B]{Theorem B} & Two classes reduce to one variance and an upper envelope of lines & \hyperref[pf:B]{p.~\pageref*{pf:B}}\\
\bottomrule
\end{tabularx}
\end{center}
\section{Introduction}
In resampling \cite{d,g} the variance of the count $K_1$ in one class can be too small for minimax performance.
\begingroup
\setlength{\intextsep}{8pt}
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[line cap=round,line join=round]
\begin{scope}[x=6cm,y=2.95cm]
\draw[->](.08,0)--(1.06,0) node[right]{$v$};
\draw[->](.08,0)--(.08,1) node[above]{variance};
\draw[cool](.16,.16)--(.94,.94);
\draw[hot](.16,.40)--(.94,.01);
\draw[ash,dashed](.16,.24)--(.94,.24);
\draw[ash,dotted](.32,0)--(.32,.32);
\node[pt] at(.32,.32){};
\node[below] at(.32,0){$.32$};
\node[above left] at(.67,.67){$v$};
\node[above right,rust] at(.51,.225){$.48-v/2$};
\node[below] at(.91,.235){$.24$};
\end{scope}
\node[align=left,anchor=west] at(7,1.8){$p=(.4,.4,.6,.6)$\\one class versus\\one from each\\$v=\Var K_1$};
\end{tikzpicture}
\caption{A whole class and a split pair balance at $v=0.32$, before division by $N^2$.}\label{fig:key}
\end{figure}
\endgroup
\section{Compression to count vectors}
For particle weights $w_i\ge0$ summing to one, require integer offspring counts $C_i$ of means $Nw_i$ summing to $N$. Write $Nw_i=d_i+p_i$ with integer part $d_i$. Minimizing individual variances means rounding to neighbours, since $(C_i-d_i)(C_i-d_i-1)\ge0$. Write $C_i=d_i+X_i$ with bits of means $p_i$.

Such rounding exists because the sum of the fractions is integral and every fractional vertex candidate in the corresponding cube slice admits opposite perturbations in two coordinates.

Omit deterministic coordinates. Partition the rest into classes of sizes $n_j$ and common fractions $p_j$ (now indexed by class). Put $\mu_j=n_jp_j$, $M=\sum_j\mu_j$. The loss is the supremum of $\Var(\sum_i f_i C_i)$ over $0\le f_i\le1$. Divide by $N^2$ for the resampled average.
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:A}
Minimize over laws of integer vectors $K$ with $0\le K_j\le n_j$, $\sum K_j=M$ and $\E K_j=\mu_j$. The optimal loss is the minimum of the maximum over integers $0\le a_j\le n_j$ of
\[
 \E\left[
 \left(\sum_j \frac{a_j}{n_j}(K_j-\mu_j)\right)^2+
 \sum_{j:n_j>1}\frac{a_j(n_j-a_j)K_j(n_j-K_j)}{n_j^2(n_j-1)}
 \right].
\]
An optimal resampler draws $K$ and independently selects uniform subsets of the specified sizes inside each class.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:A}
The variance is convex in $f$, so a vertex of the cube attains the maximum. Because the means are fixed, the variance for each such subset is linear in the law of $X$. Averaging that law over permutations within each class cannot increase the worst variance. These permutations act on the residual bits, even if integer parts differ. Conditional on their totals the bits are now uniform on the product of the subset families.

A subset taking $a_j$ particles from class $j$ has conditional hit mean $a_jK_j/n_j$. For two distinct selected positions the conditional probability of both bits being one is $K_j(K_j-1)/(n_j(n_j-1))$. Expanding the conditional variance and adding the variance of the conditional mean gives the display. Conversely the stated draws preserve all bit means. Introducing a common upper bound yields a linear program with at most $\prod_j(n_j+1)$ probabilities and as many subset inequalities.
\end{proof}

\section{Two fractional parts}
Let $L=\max(0,M-n_2)$, $U=\min(n_1,M)$, $\mu=\mu_1$, $r=\mu-\lfloor\mu\rfloor$.
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:B}
Minimize the upper envelope of the displayed costs as affine functions of $v=\Var K_1$ on
\[
 r(1-r)\le v\le (\mu-L)(U-\mu).
\]
Use $v(a_1/n_1-a_2/n_2)^2$ for the first term and replace each $K_j(n_j-K_j)$ by $\mu_j(n_j-\mu_j)-v$ in the second. An optimal law needs at most three count vectors.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:B}
The replacement follows from $K_2=M-K_1$. Adjacent rounding minimizes the variance and the endpoint mixture maximizes it by $(K_1-L)(U-K_1)\ge0$. Mixing fills the interval. A distribution on more than three counts has a nonzero perturbation preserving total mass and the first two moments. Move to a zero probability and repeat.
\end{proof}

For Figure~\ref{fig:key} let $N=2$ and $d_i=0$. Up to complements the nonempty proper subsets are singletons, a whole class, or one of each. Their variances are $.24,v,.48-v/2$. The minimum is $.32$, realized by probabilities $0.28,0.64,0.08$ at $K_1=0,1,2$. Adjacent class rounding gives $.40$.As a check on the scale of the game, a uniformly random test subset, with independent fair inclusion of each coordinate, has average variance $\sum_i p_i(1-p_i)/4$. Indeed the count covariance matrix annihilates the constant vector, and the random indicator has covariance $I/4$. Thus even the optimal worst variance is at least this large. A sharper check uses a uniform subset of size $a$ from $n\ge2$ nondeterministic coordinates. The multiplier $1/4$ then becomes $a(n-a)/(n(n-1))$, by the same calculation on the centred subspace. Taking $a=2$ in Figure~\ref{fig:key} gives $.32$, independently certifying optimality against all balanced laws.

\section{Choosing pairs by their transfer variance}
The previous finite game grows with the number of distinct fractions. Here we use a variant of pivotal sampling \cite{dt}. Our objective concerns the worst test function, chosen with knowledge of the sampling scheme. We continue to measure variance before division by $N^2$.

At current fractional vector $x$ put
\[
 v_i=x_i(1-x_i),\quad V=\sum_i v_i,\quad
 d_{ij}=\min\{x_ix_j,(1-x_i)(1-x_j)\}.
\]
Choose an unordered pair of fractional coordinates with probabilities proportional to
\[
 \frac{v_i v_j}{d_{ij}}=\max\{x_ix_j,(1-x_i)(1-x_j)\}.
\]
On the line preserving their sum take one of the two endpoints of the unit-square segment with probabilities preserving the current mean. Repeat until integral. At least one bit is finished at each step. An isolated fractional coordinate is impossible because the total is integral.

\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:C}
For initial $V_0=\sum_i p_i(1-p_i)$ the worst variance of this rule for tests in $[0,1]$ is at most
\[
 \frac{V_0}{4}+\frac18+\frac18\log\max(1,2V_0).
\]
Every unbiased integer count law with the prescribed total, including laws without adjacent rounding, has worst variance at least $V_0/4$.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:C}
A random independent fair indicator on the coordinates gives an average test variance equal to a quarter of the trace, as before. Each integer coordinate has variance at least $p_i(1-p_i)$. This proves the lower bound.

Condition on a pair. The signed first-coordinate move $Z$ has mean zero and variance $d_{ij}$, the product of the two available step lengths. The conditional expected decrease of $V$ is $2d_{ij}$. Moreover $V$ decreases pathwise since at either endpoint the sum of the two squares increases. For a subset $A$ the increment variance is $d_{ij}$ if the pair crosses and zero otherwise. Our choice cancels this factor. With $W=\sum_{i\in A}v_i$ the ratio of expected variance increment to expected decrease of $V$, conditional on the current vector, is
\[
 \frac{W(V-W)}{V^2-\sum_i v_i^2}
 \le \frac{V}{4(V-1/4)}\le \frac14+\frac1{8V}
 \qquad (V\ge1/2).
\]

Here a step can jump below $1/2$. To account for that last step, use
\[
 G(V)=\frac V4+\frac18
 \begin{cases} \log(2V),&V\ge1/2,\\ 2V-1,&0\le V\le1/2.\end{cases}
\]
Its concavity gives $G(V)-G(V')\ge G'(V)(V-V')$ on a move. Below $1/2$ use the trivial ratio $1/2=G'(V)$. Summing conditional bounds, orthogonality of martingale increments gives variance at most $G(V_0)-G(0)$. Since $G(0)=-1/8$, the bound follows. Convexity in the test extends the conclusion from subsets to the cube.
\end{proof}

\begin{proposition}\label{prop:sampler}
With unit-cost arithmetic, uniform index selection and Bernoulli draws at specified probabilities, the pair rule takes linear expected time and linear space.
\end{proposition}
\begin{proof}\phantomsection\label{pf:prop:sampler}
Keep fractional coordinates in an array, deleting a finished coordinate by swapping it with the last active entry. With two entries choose both. Otherwise propose a uniform distinct pair and accept it with probability $\max(x_i x_j,(1-x_i)(1-x_j))$. Retry independently on rejection. This gives the desired law. At least a quarter of the pairs lie on the same side of $1/2$, by splitting $m\ge3$ indices as evenly as possible and counting pairs within the two parts. Such a pair has acceptance probability at least $1/4$. Hence the expected number of proposals per step is at most sixteen. Each step deletes at least one entry. This counts arithmetic and sampling operations, with no assumption of bounded denominators.
\end{proof}

\section{Anisotropic tests}
Protecting a single test can conceal poor performance in another direction. The same calculation yields an inequality for every vector with the leading term controlled by its individual coordinates.

\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:D}
For any deterministic real test vector $f$ and constant $c$, the variance of the weighted offspring sum is at most
\[
 \sum_i p_i(1-p_i)(f_i-c)^2+
 \frac12\|f-c\mathbf 1\|_\infty^2
 \left[1+\log\max(1,2V_0)\right].
\]
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:D}
Translate by $c$ and write $M=\|f\|_\infty$, $U=\sum v_i f_i^2$. On a chosen pair the expected decrease of $U$ is $d_{ij}(f_i^2+f_j^2)$, and the variance increment is $d_{ij}(f_i-f_j)^2$. After averaging and multiplying by the common probability normalizer, their difference, variance minus decrease, is
\[
 -2\sum_{i<j}v_i v_j f_i f_j
 =\sum_i v_i^2 f_i^2-(\sum_i v_i f_i)^2\le M^2 V/4.
\]
For $V\ge1/2$, divide by $V^2-\sum v_i^2$ to bound the excess per unit expected decrease of $V$ by $M^2/(2V)$. Below $1/2$ it is at most $M^2$ by $-2 f_i f_j\le2M^2$. Use the same concave potential argument with $4M^2(G(V)-V/4)$ and telescope $U$. This proves the inequality.
\end{proof}
\section{A constant bound by coupling two copies}
We now change the design. The maximum-entropy law on residual bit vectors with prescribed marginals and fixed sum is a rejective sampling law. For asymptotic expansions of its inclusion probabilities see Boistard, Lopuha\"a and Ruiz-Gazen \cite{blr}. The next argument gives a nonasymptotic error bound using only a random bisection. It does not require individual fractions to stay away from zero or one.

Drop integral coordinates and write $V=\sum_i v_i$ with $v_i=p_i(1-p_i)$ at the initial fractions. Suppose $V>0$. For any real $f$ define
\[
 R=\max_i f_i-\min_i f_i,\qquad
 c=\sum_i v_i f_i/V,\qquad A=\sum_i v_i(f_i-c)^2 .
\]
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:E}
For rejective bits $X$ with the prescribed means,
\[
 A-5R^2\le \Var(f^TX)\le A+R^2/4.
\]
In particular the minimax variance over all unbiased integer laws, for tests in $[0,1]$, lies in $[V/4,V/4+1/4]$.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:E}
There is a strictly positive feasible law on all size-$M$ subsets, where $M=\sum p_i$. Indeed subtract a sufficiently small mixture component of the uniform law. The remaining means after normalization still lie in the cube slice, hence are feasible. Entropy maximization therefore gives a positive law by the infinite inward derivative at zero. The multiplier equations, or orthogonality of the entropy gradient to all margin-preserving perturbations, give
\[
 \Pr(X=x)\propto\prod_i w_i^{x_i},\qquad \sum_i x_i=M,
\]
with positive weights.

Take an independent copy $Y$ and condition on $X+Y$. On $D=\{i:X_i\ne Y_i\}$ the two samples divide the indices uniformly into equal halves. Every such split has the same product weight. With $d=|D|$, the conditional signs of $X-Y$ there have mean zero, square one and distinct-pair product mean $-1/(d-1)$ since they sum to zero. Hence
\[
 \Var(f^T X)=\frac12\E\left[
 \frac d{d-1}\sum_{i\in D}(f_i-\bar f_D)^2\right],
\]
using zero for empty $D$. The part with multiplier one is at most $A$, since centring at $c$ only increases the sum and $\Pr(i\in D)=2v_i$. The remainder is at most $R^2/4$ by centring at the midrange and using $d/(d-1)\le2$. Also $A\le VR^2/4$ by the midrange argument.

For the other direction put $Z_i=\ind_{i\in D}$ and $S=\sum Z_i(f_i-c)$. The part with multiplier one equals $A-\E[S^2/d]/2$. We have $\E S=0$. Let $C$ be the covariance matrix of $X$. Its off-diagonal entries are nonpositive. Indeed for two distinguished coordinates the sign reduces to that of $e_{M-2}e_M-e_{M-1}^2$, where the $e_j$ are elementary symmetric sums of the other weights, extended by zero. Log concavity follows by successive convolution with $(1,w_i)$ or directly by Newton's inequalities.

Since $C\mathbf1=0$, $\sum_{i\ne j}|C_{ij}|=V$. Expanding $Z_i=X_i+Y_i-2X_iY_i$ gives for $i\ne j$
\[
 \Cov(Z_i,Z_j)=2(1-2p_i)(1-2p_j)C_{ij}+4C_{ij}^2 .
\]
Thus all absolute covariance entries of $Z$ sum to at most $5V$, using $|C_{ij}|\le1/4$ and diagonal sum at most $2V$. In particular $\Var d\le5V$ and $\E S^2\le5VR^2$. On $d\ge V$ the contribution to $\E[S^2/d]$ is at most $5R^2$. On $0<d<V$, use $|S|\le dR$ and $\Pr(d<V)\le5/V$ by Chebyshev since $\E d=2V$. This contributes at most another $5R^2$.
\end{proof}

The additive comparison is useful even when there are many tiny weights and few large ones. This design requires the rejective weights giving the desired margins.

\Needspace{6\baselineskip}\section{Questions}
What is the smallest dimension-free additive constant for the worst unit-interval variance above $V/4$? Can one attain the optimal constant in expected linear time without calibrating rejective weights?
\section*{A spectral bound for rejective sampling}
The bisection in Theorem~\ref{thm:E} controls the error in units of
the range. A relative bound would also control contrasts concentrated
on very rare inclusions. For a candidate sharp constant, consider
two classes of $m$ labels each, sample size $m$, and rejective
weights $1$ and $(t/m)^2$. Counting samples with $j$ labels from the
second class suggests the limiting weights $t^{2j}/(j!)^2$.
Define
\[
 \Pr(K_t=j)=
 \frac{t^{2j}/(j!)^2}{\sum_{\ell\ge0}t^{2\ell}/(\ell!)^2},
 \quad j\ge0,\qquad
 B_*=\sup_{t>0}\bigl(4\Var K_t-2\E K_t\bigr).
\]
The contrast between the two classes motivates testing this same
constant for every direction, including for heterogeneous margins
outside the asymptotic regime of \cite{blr}.

\begin{slateconjecture}
For every rejective design with $V>0$ and every real $f$,
\[
 A\le \Var(f^T X)\le (1+B_*/V)A .
\]
The upper coefficient $B_*$ is optimal over all dimensions, sample
sizes and margins.
\end{slateconjecture}

\begin{slatequestion}
If $A>0$ and $V(\Var(f^TX)/A-1)\to B_*$ for a sequence of
rejective designs, must $\max_i v_i\to0$ and, along a subsequence,
\[
 \sum_{p_i\le1/2}p_i,\quad
 \sum_{p_i>1/2}(1-p_i)
 \ \longrightarrow\ \E K_t
\]
for the same maximizing $t$? Must the contrast, centred and scaled
to $A=1$, approach a two-class contrast in the $v_i$-weighted
Euclidean norm?
\end{slatequestion}

\begin{slatequestion}
If the law of the bits may be chosen freely with the given margins
and fixed sum, can one always achieve
$\Var(f^TX)\le(1+1/(2V))A$ simultaneously for all real $f$?
The two complementary bits with equal probabilities suggest the
coefficient $1/2$ for this design problem.
\end{slatequestion}


\begin{thebibliography}{10}
\bibitem{d} R. Douc, O. Capp\'e and E. Moulines, \emph{Comparison of resampling schemes for particle filtering}, \href{https://arxiv.org/abs/cs/0507025}{preprint (2005)}, arXiv:cs/0507025.
\bibitem{g} M. Gerber, N. Chopin and N. Whiteley, \emph{Negative association, ordering and convergence of resampling methods}, \href{https://arxiv.org/abs/1707.01845}{preprint}, arXiv:1707.01845.
\bibitem{dt} J.-C. Deville and Y. Till\'e, \emph{Unequal probability sampling without replacement through a splitting method}, Biometrika 85 (1998), 89--101.
\bibitem{blr} H. Boistard, H. P. Lopuha\"a and A. Ruiz-Gazen, \emph{Approximation of rejective sampling inclusion probabilities and application to high order correlations}, \href{https://arxiv.org/abs/1207.5654}{arXiv:1207.5654}.
\end{thebibliography}
\end{document}